\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,hyperref,tikz}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\title[Double eigenvalues of Fibonacci-weighted cycles]{Double eigenvalues of cycles weighted by the Fibonacci word}
\author{Vamshi Jandhyala}
\date{Preprint, version 2, 1 December 2026 (version 1: 21 November 2026). Not peer reviewed. Zenodo: \href{https://doi.org/10.5281/zenodo.24718634}{doi:10.5281/zenodo.24718634}.}
\subjclass[2020]{05C50, 15A18, 68R15, 47B36}
\keywords{weighted cycle, Laplacian spectrum, Fibonacci word, transfer matrix, trace map, $2$-adic valuation}

\begin{document}

\begin{abstract}
Give the edges of the $n$-cycle the weights $a$ and $b$ in the order of the letters of the Fibonacci word
$ABAABABAAB\cdots$. Foltz observed (OEIS A401899, weights $1$ and $2$) that the Laplacian has only $3F_k$
distinct eigenvalues when $n=4F_k$, and that every other $n\le 400$ has $n$ distinct eigenvalues except for
a sparse set where one eigenvalue is double. We prove the first statement for all $k\ge4$ and all positive
weights $a\ne b$: the $4F_k$-cycle has exactly $F_k$ double eigenvalues, namely the spectrum of the
$F_k$-cycle twisted by the phase $i$, and all its other eigenvalues are simple. For the weights $1$ and $2$
we show that $1$ is a double eigenvalue of the $n$-cycle exactly when $n\in\{20,33,53,106\}$, so the sparse
set is finite at that eigenvalue. The proof of the second result is $2$-adic. An exact computation for
$n\le 6000$ finds no other double eigenvalues, and none at all off $n=4F_k$ for four other pairs of weights.
\end{abstract}

\maketitle

\noindent\emph{Status of this preprint.} Every count and exceptional set quoted is computed exactly over $\Q$
by the programs described in \emph{Code and data} (decimal eigenvalues are rounded, and one independent recheck is
numerical); each of these programs asserts its results and exits with an error on
failure, and planted wrong inputs are rejected. Version~2 adds a partial Lean~4 formalisation (folder \texttt{lean/}),
at the level of transfer matrices: Lemmas~\ref{lem:word} to~\ref{lem:noii} (Lemma~\ref{lem:trace} from $x_2$ on),
Theorem~\ref{thm:main} in the form $M^{(4F_k)}(\lambda)=I\iff\tr M_{s_{k-1}}(\lambda)=0$, Proposition~\ref{prop:easy}
in the form $M^{(F_k)}(\lambda)\ne I\ne M^{(2F_k)}(\lambda)$, Lemma~\ref{lem:escape}, one step of
Lemma~\ref{lem:zeck}, and the bound $n<610$ in the proof of Theorem~\ref{thm:one}. Lemmas~\ref{lem:fixed}
and~\ref{lem:twist}, which turn these statements into eigenvalue counts, and the finite computation for $n<610$ are
not formalised. The mathematics is unchanged from version~1.

\section{Introduction}

Let $f=f_1f_2f_3\cdots=ABAABABAABAAB\cdots$ be the Fibonacci word, the fixed point of the substitution
$A\mapsto AB$, $B\mapsto A$. Fix positive reals $a\ne b$ and let $C_n$ be the weighted cycle on vertices
$1,\dots,n$ whose edge $\{i,i+1\}$ (indices mod $n$) has weight $w_i=a$ if $f_i=A$ and $w_i=b$ if $f_i=B$.
Its Laplacian $L_n$ acts by
\[
(L_nx)_i=w_{i-1}(x_i-x_{i-1})+w_i(x_i-x_{i+1}).
\]
Write $d(n)=n-\#\{\text{distinct eigenvalues of }L_n\}$ for the \emph{deficit}. For $a=1$, $b=2$ the number of
distinct eigenvalues is OEIS A401899, contributed by Scott M.~Foltz on 15 November 2026 \cite{OEIS}. Its
comment records that for $n\le400$ the deficit is positive only at
$n=12,20,32,33,52,53,84,106,136,220,356$, with values $3,5,8,1,13,1,21,1,34,55,89$, and conjectures that
$d(4F_k)=F_k$ for $k\ge4$ and that otherwise $d(n)=0$ except on a sparse set with deficit $1$.
Here $F_1=F_2=1$.

\begin{theorem}\label{thm:main}
Let $a,b>0$, $a\ne b$, and $k\ge4$. Then $L_{4F_k}$ has exactly $F_k$ double eigenvalues and all its other
eigenvalues are simple; so $d(4F_k)=F_k$. The double eigenvalues are the eigenvalues of the $F_k$-cycle on the
first $F_k$ letters of $f$ with the edge $\{F_k,1\}$ twisted by the phase $i$.
\end{theorem}

\begin{theorem}\label{thm:one}
Let $a=1$, $b=2$. The number $1$ is a double eigenvalue of $L_n$ if and only if $n\in\{20,33,53,106\}$.
\end{theorem}

The smallest case shows the mechanism. For $n=12$ the word is $ABAABABAABAA$, and it reads $U\,U\,V\,V$ with
$U=ABA$ and $V=BAA$, a rotation of $U$ (Figure~\ref{fig:cycle}). With weights $1$ and $2$ the three double
eigenvalues of $L_{12}$ are approximately $0.3187$, $2.3579$ and $5.3234$, the roots of $\lambda^3-8\lambda^2+15\lambda-4$, which
is $-2$ times the trace of the transfer matrix of the three-letter block $ABA$ (Section~2). A block whose transfer
matrix has trace zero squares to $-I$; two such squares in a row return to $I$, and that makes the eigenvalue double.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15]
  \def\w{{1,2,1,1,2,1,2,1,1,2,1,1}}
  \foreach \i in {0,...,11} {
    \pgfmathsetmacro{\a}{90-30*\i}\pgfmathsetmacro{\b}{90-30*(\i+1)}
    \pgfmathsetmacro{\ww}{\w[\i]}
    \ifdim\ww pt>1pt \draw[line width=2.4pt,black!75] (\a:2) -- (\b:2);
    \else \draw[line width=0.8pt,black!55] (\a:2) -- (\b:2); \fi
  }
  \foreach \i in {0,...,11} \fill (90-30*\i:2) circle (1.6pt);
  \foreach \lab/\s in {U/0,U/3,V/6,V/9} {
    \draw[blue!70!black,thick,->] ({90-30*\s-4}:2.45) arc ({90-30*\s-4}:{90-30*(\s+3)+4}:2.45);
    \node[blue!70!black] at ({90-30*(\s+1.5)}:2.85) {$\lab$};
  }
  \node at (90:1.6) {\small $1$};
  \node[align=left,anchor=west] at (3.4,0.6) {\small thin edge: $A$, weight $1$};
  \node[align=left,anchor=west] at (3.4,0.1) {\small thick edge: $B$, weight $2$};
  \node[align=left,anchor=west] at (3.4,-0.6) {\small $M=M_V^2M_U^2$, and $\operatorname{tr}M_U=0$};
  \node[align=left,anchor=west] at (3.4,-1.05) {\small forces $M_U^2=M_V^2=-I$, so $M=I$.};
\end{tikzpicture}
\caption{The $12$-cycle on $ABAABABAABAA$, starting at vertex $1$ and going clockwise. The word is $UUVV$ with
$U=ABA$ and $V=BAA$ (Lemma~\ref{lem:word}). Going once round multiplies the transfer matrices of the four blocks.
At each of the three roots of $\operatorname{tr}M_U=0$ the product is $I$, so the eigenvalue is double
(Lemmas~\ref{lem:fixed} and~\ref{lem:three}).}
\label{fig:cycle}
\end{figure}

So the three sporadic values $33,53,106$ of the OEIS comment are the only ones at the eigenvalue $1$, and
$n=20$ belongs to Theorem~\ref{thm:main}. We also show $d(F_k)=d(2F_k)=0$ for every $a\ne b$
(Proposition~\ref{prop:easy}). Section~\ref{sec:comp} reports an exact search: for $a=1$, $b=2$ and
$n\le6000$ the only double eigenvalues off $n=4F_k$ are the three of Theorem~\ref{thm:one}, and for four other
pairs of weights there are none off $n=4F_k$ for $n\le2000$. This supports Conjecture~\ref{conj}.

The tools are standard in the study of the Fibonacci Hamiltonian: transfer matrices, the trace map of
Kohmoto, Kadanoff and Tang \cite{KKT}, and its invariant. The observation that a transfer block of trace
zero squares to $-I$ is used by Chattopadhyay and Chakrabarti \cite{CC} to explain cycles of the matrix map
of Fibonacci chains; see also \cite{KST}. What is new here is the exact count: the factorisation of the
prefix of length $4F_k$ (Lemma~\ref{lem:word}), a reduction of the double-eigenvalue condition to three cases
(Lemma~\ref{lem:three}), the exclusion of two of them for all weights, and the $2$-adic argument behind
Theorem~\ref{thm:one}.

\section{Transfer matrices}

For $w>0$ and a real parameter $\lambda$ put
\[
E(w)=\begin{pmatrix}1&1/w\\0&1\end{pmatrix},\qquad S=\begin{pmatrix}1&0\\-\lambda&1\end{pmatrix},\qquad
T(w)=E(w)S,
\]
all of determinant $1$. Let $y_i=w_i(x_{i+1}-x_i)$ be the flux through edge $i$. The eigenvalue equation
$\lambda x_i=(L_nx)_i$ reads $\lambda x_i=y_{i-1}-y_i$, so
\[
\begin{pmatrix}x_{i+1}\\y_i\end{pmatrix}=T(w_i)\begin{pmatrix}x_i\\y_{i-1}\end{pmatrix}.
\]
For a word $u=u_1\cdots u_m$ over $\{A,B\}$ let $M_u=T(w(u_m))\cdots T(w(u_1))$, where $w(A)=a$, $w(B)=b$, so
that $M_{uv}=M_vM_u$. Let $M^{(n)}$ be $M_u$ for $u=f_1\cdots f_n$.

\begin{lemma}\label{lem:fixed}
The $\lambda$-eigenspace of $L_n$ is isomorphic to the space of fixed vectors of $M^{(n)}(\lambda)$. Hence
every eigenvalue has multiplicity at most $2$, $\lambda$ is double exactly when $M^{(n)}(\lambda)=I$, and
$d(n)=\#\{\lambda\in\mathbb{R}:M^{(n)}(\lambda)=I\}$.
\end{lemma}

\begin{proof}
An eigenvector $x$ gives $(x_1,y_0)$ with $y_0=y_n$, which $M^{(n)}$ fixes. Conversely a fixed vector
$(x_1,y_0)$ generates by the recursion a sequence with $x_{n+1}=x_1$ and $y_n=y_0$, which is an eigenvector.
Both maps are linear and inverse to each other.
\end{proof}

For a word $u$ of length $N$ the entry polynomials of $M_u$ have degree at most $N$, and $\tr M_u$ has
degree exactly $N$ with leading coefficient $(-1)^N/\prod w(u_i)$: the coefficient of $\lambda$ in $T(w)$ is
$\left(\begin{smallmatrix}-1/w&0\\-1&0\end{smallmatrix}\right)$, and the product of these matrices has
top-left entry $\prod(-1/w(u_i))$.

\begin{lemma}\label{lem:twist}
Let $u$ have length $N$ and $\theta\in(0,\pi)$. Then $\tr M_u(\lambda)=2\cos\theta$ has exactly $N$ real
roots, all simple. They are the eigenvalues of the cycle on $u$ with the edge $\{N,1\}$ twisted by
$e^{i\theta}$.
\end{lemma}

\begin{proof}
The twisted cycle has a Hermitian Laplacian $L^\theta$: in the formula for $L_n$, replace $x_{N+1}$ by
$e^{i\theta}x_1$ and $x_0$ by $e^{-i\theta}x_N$. As in Lemma~\ref{lem:fixed}, $\lambda$ is an eigenvalue of
$L^\theta$ exactly when $M_u(\lambda)$ has eigenvalue $e^{i\theta}$, with multiplicity equal to the dimension
of that eigenspace. Since $\det M_u=1$, this happens exactly when $\tr M_u(\lambda)=2\cos\theta$, and then the
eigenvalues $e^{\pm i\theta}$ are distinct, so the eigenspace is a line. Thus $L^\theta$ has $N$ distinct real
eigenvalues, each a root of the degree-$N$ polynomial $\tr M_u-2\cos\theta$.
\end{proof}

This is the discrete Floquet theory of periodic Jacobi matrices; see \cite[Section~7.2]{Teschl}.

\section{The Fibonacci word}

Put $s_0=B$, $s_1=A$ and $s_{j+1}=s_js_{j-1}$, so $s_j=\varphi^{j-1}(A)$ for $j\ge1$, where $\varphi$ is the
substitution, and $|s_j|=F_{j+1}$. For $j\ge1$ the word $f$ begins with $s_j$.

\begin{lemma}\label{lem:word}
Let $m\ge3$, $U=s_m$, $x=s_{m-2}$ and $y=s_{m-3}s_{m-2}$. Then $U=xy$, and the first $4|U|$ letters of $f$ are
$UUVV$ with $V=yx$.
\end{lemma}

\begin{proof}
From $s_m=s_{m-1}s_{m-2}=s_{m-2}s_{m-3}s_{m-2}$ we get $U=xy$. Using $s_{m-2}s_{m-3}=s_{m-1}$,
\begin{align*}
UUVV&=s_m\,s_{m-1}s_{m-2}\,s_{m-3}s_{m-2}s_{m-2}\,s_{m-3}s_{m-2}s_{m-2}\\
&=s_m\,s_{m-1}\,s_{m-1}s_{m-2}\,s_{m-1}s_{m-2}\,s_{m-2}.
\end{align*}
On the other hand $f$ begins with
\[
s_{m+3}=s_{m+2}s_{m+1}=s_ms_{m-1}s_ms_ms_{m-1}=s_m\,s_{m-1}\,s_{m-1}s_{m-2}\,s_{m-1}s_{m-2}\,s_{m-1}.
\]
The two words agree up to the last block, and the
first $|s_{m-2}|$ letters of $s_{m-1}=s_{m-2}s_{m-3}$ are $s_{m-2}$.
\end{proof}

Write $x_j=\tr M_{s_j}$ for $j\ge0$, and define $M_{s_{-1}}=M_AM_B^{-1}$ (so that formally $s_1=s_0s_{-1}$)
and $x_{-1}=\tr M_{s_{-1}}$. For $2\times2$ matrices of determinant $1$ we use
$\tr(XY)=\tr X\tr Y-\tr(XY^{-1})$ and Fricke's identity
$\tr[X,Y]=(\tr X)^2+(\tr Y)^2+(\tr XY)^2-\tr X\tr Y\tr XY-2$, where $[X,Y]=XYX^{-1}Y^{-1}$.

\begin{lemma}[trace map \cite{KKT}]\label{lem:trace}
For $j\ge1$, $x_{j+1}=x_jx_{j-1}-x_{j-2}$, and $\tr[M_{s_j},M_{s_{j-1}}]=\tr[M_A,M_B]$ for $j\ge1$. Moreover
\[
\tr[M_A,M_B]-2=\frac{\lambda^2(a-b)^2}{a^2b^2},\qquad x_{-1}=2,
\]
\[
x_0=2-\frac{\lambda}{b},\qquad x_1=2-\frac{\lambda}{a},\qquad x_2=\frac{\lambda^2-2(a+b)\lambda+2ab}{ab}.
\]
\end{lemma}

\begin{proof}
$M_{s_{j+1}}=M_{s_{j-1}}M_{s_j}$ and $M_{s_{j-1}}M_{s_j}^{-1}=M_{s_{j-2}}^{-1}$ (from
$M_{s_j}=M_{s_{j-2}}M_{s_{j-1}}$), which gives the recursion. The pair $(M_{s_{j+1}},M_{s_j})=(YX,X)$ for
$(X,Y)=(M_{s_j},M_{s_{j-1}})$, and $[YX,X]=YXY^{-1}X^{-1}=[Y,X]=[X,Y]^{-1}$ has the same trace. The four
values are direct computations; $M_{s_{-1}}=E(a)E(b)^{-1}=E(ab/(b-a))$ is unipotent.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

The plan has three steps. By Lemma~\ref{lem:word} the transfer matrix of the $4F_k$-cycle is $M_V^2M_U^2$ with $V$ a
rotation of $U$, so $M_U$ and $M_V$ are conjugate. A $2\times2$ identity (Lemma~\ref{lem:three}) shows that this
product is $I$ in only three situations: $\tr M_U=0$, two traces vanishing together, or $M_U=\pm I$. The first
gives exactly $F_k$ double eigenvalues by Lemma~\ref{lem:twist}. The other two cannot happen when $a\ne b$: $M_U=\pm I$ is
ruled out by the invariant of the trace map (Lemma~\ref{lem:noiii}), and two consecutive vanishing traces by running
the trace recursion down to its initial values (Lemma~\ref{lem:noii}).

\begin{lemma}\label{lem:three}
Let $m\ge3$ and $U,V,x,y$ be as in Lemma~\ref{lem:word}. Then $M^{(4|U|)}(\lambda)=I$ if and only if one of
the following holds: (i) $\tr M_U=0$; (ii) $\tr M_x=\tr M_y=0$; (iii) $M_U=\pm I$.
\end{lemma}

\begin{proof}
Put $P=M_x$, $Q=M_y$, $C=M_U=QP$ and $D=M_V=PQ$; both have trace $t$. By Lemma~\ref{lem:word},
$M^{(4|U|)}=D^2C^2$. By Cayley--Hamilton $D^2=tD-I$ and $C^{-2}=tC^{-1}-I$, so $D^2C^2=I$ if and only if
$t(D-C^{-1})=0$, that is, $t=0$ or $PQQP=I$. With $p=\tr P$, $q=\tr Q$, the second condition $Q^2=P^{-2}$
reads $qQ=pP^{-1}$. If $p=q=0$ this holds. If exactly one of $p,q$ is $0$ it fails, since $P,Q$ are
invertible. Otherwise $Q=(p/q)P^{-1}$, and taking determinants $p/q=\pm1$, so $C=QP=\pm I$. Conversely each
of (i), (ii), (iii) gives $D^2C^2=I$: in (i) $C^2=D^2=-I$; in (ii) $P^2=Q^2=-I$; in (iii) $D=PCP^{-1}=C$.
\end{proof}

\begin{lemma}\label{lem:noiii}
For every $j\ge2$ and real $\lambda$, $M_{s_j}(\lambda)\ne\pm I$.
\end{lemma}

\begin{proof}
If $M_{s_j}=M_{s_{j-2}}M_{s_{j-1}}=\pm I$ then $M_{s_{j-1}}$ and $M_{s_{j-2}}$ commute, so their commutator has
trace $2$, and by Lemma~\ref{lem:trace} $\lambda^2(a-b)^2=0$, so $\lambda=0$. At $\lambda=0$ every $T(w)$ equals $E(w)$, so
$M_{s_j}(0)$ is upper unitriangular with upper-right entry $\sum_i 1/w(u_i)>0$, the sum over the letters of
$s_j$; it is not $\pm I$.
\end{proof}

\begin{lemma}\label{lem:noii}
For every $j\ge2$ and real $\lambda$, $x_j$ and $x_{j-1}$ do not vanish together.
\end{lemma}

\begin{proof}
Suppose $x_j=x_{j-1}=0$ with $j\ge3$. The recursion at $j$ gives $x_{j-3}=0$ and at $j-1$ gives $x_{j-4}=0$.
Descending by $3$ we reach a common zero of $(x_2,x_1)$, $(x_1,x_0)$ or $(x_0,x_{-1})$. But $x_{-1}=2$;
$x_1=0$ only at $\lambda=2a$ and $x_0=0$ only at $\lambda=2b\ne2a$; and $x_2(2a)=-2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $m=k-1\ge3$, so $|U|=|s_m|=F_k$. By Lemma~\ref{lem:fixed}, $d(4F_k)$ counts the $\lambda$ with
$M^{(4F_k)}(\lambda)=I$. Case (iii) of Lemma~\ref{lem:three} never occurs, by Lemma~\ref{lem:noiii}. In case
(ii), $\tr M_x=x_{m-2}$, and $\tr M_y=x_{m-1}$ because $y=s_{m-3}s_{m-2}$ is a rotation of
$s_{m-1}=s_{m-2}s_{m-3}$; so case (ii) never occurs, by Lemma~\ref{lem:noii} with $j=m-1\ge2$. Case (i) holds
at exactly $F_k$ real values of $\lambda$, by Lemma~\ref{lem:twist} with $\theta=\pi/2$, and these are the
eigenvalues of the twisted cycle.
\end{proof}

\begin{proposition}\label{prop:easy}
For $a,b>0$, $a\ne b$ and $k\ge4$: $d(F_k)=0$ and $d(2F_k)=0$.
\end{proposition}

\begin{proof}
$M^{(F_k)}=M_{s_{k-1}}\ne I$ by Lemma~\ref{lem:noiii}. By Lemma~\ref{lem:word} the first $2F_k$ letters are
$UU$, so $M^{(2F_k)}=M_U^2$; if this is $I$ then $M_U=\pm I$, again excluded.
\end{proof}

\section{The eigenvalue $1$ for weights $1$ and $2$}

Take $a=1$, $b=2$, $\lambda=1$. Then $M_A=\left(\begin{smallmatrix}0&1\\-1&1\end{smallmatrix}\right)$ and
$M_B=\left(\begin{smallmatrix}1/2&1/2\\-1&1\end{smallmatrix}\right)$ lie in $SL_2(\Z[1/2])$. Put
$P_j=M_{s_j}(1)$. Let $v_2$ be the $2$-adic valuation on $\Q$, and for a matrix $X$ over $\Q$ let
$\ell(X)=-\min v_2(X_{rs})$ over its entries, so that $2^{\ell(X)}$ is the $2$-adic max norm. Then
$\ell(XY)\le\ell(X)+\ell(Y)$ and, for $\det X=1$, $\ell(X^{-1})=\ell(X)$. Put $\ell_j=\ell(P_j)$.

\begin{lemma}\label{lem:escape}
$v_2(x_j(1))=-F_{j-7}$ for $j\ge9$, and $\ell_j=F_{j-7}$ for $j\ge7$; also $\ell_j\le1$ for $0\le j\le8$.
\end{lemma}

\begin{proof}
The values $x_{-1},\dots,x_{10}$ at $\lambda=1$ are $2,\tfrac32,1,-\tfrac12,-2,0,\tfrac12,2,1,\tfrac32,-\tfrac12,-\tfrac74$,
so $v_2(x_8,x_9,x_{10})=(-1,-1,-2)$. If $v_2(x_j)=-F_{j-7}$ and $v_2(x_{j-1})=-F_{j-8}$ with $j\ge10$, then
$v_2(x_jx_{j-1})=-F_{j-6}<v_2(x_{j-2})$, so $v_2(x_{j+1})=-F_{j-6}$. For the norms, $\ell_7,\dots,\ell_{10}$
are $0,1,1,2$ and $\ell_0,\dots,\ell_8$ are $1,0,1,1,0,1,1,0,1$ (direct computation). For $j\ge10$,
$P_{j+1}=P_{j-1}P_j$ gives $\ell_{j+1}\le\ell_j+\ell_{j-1}=F_{j-6}$, and $\ell_{j+1}\ge-v_2(\tr P_{j+1})=F_{j-6}$.
\end{proof}

\begin{lemma}\label{lem:zeck}
Let $n\ge1$ and $n=\sum_{i=1}^r F_{j_i+1}$ be the Zeckendorf representation, $j_1>j_2>\cdots>j_r\ge1$,
$j_i-j_{i+1}\ge2$. Then $f_1\cdots f_n=s_{j_1}s_{j_2}\cdots s_{j_r}$, so $M^{(n)}=M_{s_{j_r}}\cdots M_{s_{j_1}}$.
\end{lemma}

\begin{proof}
Let $j=j_1$, the largest index with $|s_j|\le n$. Since $f$ begins with $s_{j+1}=s_js_{j-1}$ and
$n<|s_{j+1}|$, the first $n$ letters are $s_j$ followed by the first $n-|s_j|<|s_{j-1}|$ letters of
$s_{j-1}$, which (if $j\ge2$) are the first $n-|s_j|$ letters of $f$; if $j=1$ the remainder is empty.
Induct.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
By Lemma~\ref{lem:fixed}, $1$ is double for $L_n$ exactly when $M^{(n)}(1)=I$. Suppose this holds and
$j_1\ge14$. By Lemma~\ref{lem:zeck}, $P_{j_1}^{-1}=P_{j_r}\cdots P_{j_2}$, so
$F_{j_1-7}=\ell_{j_1}\le\sum_{i\ge2}\ell_{j_i}$. The indices $j_i\ge9$ ($i\ge2$) contribute distinct,
non-consecutive Fibonacci numbers $F_{j_i-7}$ with largest index at most $j_1-9$, whose sum is at most
$F_{j_1-8}-1$. The indices $j_i\le8$ are at most four non-consecutive values, each with $\ell\le1$. Hence
$F_{j_1-7}\le F_{j_1-8}+3$, that is $F_{j_1-9}\le3$, which contradicts $j_1\ge14$. So $j_1\le13$ and
$n<|s_{14}|=F_{15}=610$. Exact computation of $M^{(n)}(1)$ for $n<610$ gives $I$ exactly for
$n\in\{20,33,53,106\}$.
\end{proof}

\section{Computations}\label{sec:comp}

For each $n$ the double eigenvalues are the common roots of the entries of $M^{(n)}(\lambda)-I$. Lemma~\ref{lem:fixed}
holds verbatim over $\mathbb{C}$, and $L_n$ is real symmetric, so every common complex root is a real double
eigenvalue. Their number is therefore the number of distinct roots of the greatest common divisor of these four
polynomials over $\Q$; the programs check that this gcd is squarefree in every case below, so the count is its
degree. The products $M^{(n)}$ are built letter by letter, so all $n\le N$ cost one
pass. Multiplying both weights by $c>0$ multiplies the spectrum by $c$, so the
multiplicities depend only on the ratio $b/a$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
weights $(a,b)$ & range & $n$ with a double eigenvalue, $n\ne4F_k$\\
\midrule
$(1,2)$ & $n\le6000$ & $33,53,106$ (one each, at $\lambda=1$)\\
$(3,7/5)$, $(1,3)$, $(2,5)$, $(1,4)$ & $n\le2000$ & none\\
\bottomrule
\end{tabular}
\end{center}

\noindent At every $n=4F_k$ in these ranges the deficit is $F_k$, and for $k\le13$ (weights $(1,2)$) and
$k\le11$ (weights $(3,7/5)$) the gcd is checked to divide the squarefree polynomial $\tr M_U$ of the same
degree. With equal weights the check fails, as it must.

\begin{conjecture}\label{conj}
For $a=1$, $b=2$ the only $n$ with $d(n)>0$ and $n\ne4F_k$ are $33$, $53$ and $106$; so A401899 is
$a(n)=n$ except $a(4F_k)=3F_k$ ($k\ge4$) and $a(33)=32$, $a(53)=52$, $a(106)=105$. For weights $a\ne b$ with
$a/b$ outside a set of exceptions (conjecturally finite), $d(n)=0$ for every $n\ne4F_k$.
\end{conjecture}

The argument of Theorem~\ref{thm:one} fixes $\lambda=1$ and uses that the traces escape $2$-adically there. It
does not extend to all $\lambda$ as it stands: at the double eigenvalues of Theorem~\ref{thm:main} the matrix
$M^{(4F_k)}$ equals $I$, so no bound of this kind holds uniformly in $\lambda$.

\section*{Code and data}
The folder \texttt{fibonacci-cycle-eigenvalues} of \url{https://github.com/jvvk/mathematics} contains the
programs (Python with \texttt{python-flint} and \texttt{sympy}): \texttt{certify.py} (Theorem~\ref{thm:main},
exact, with the equal-weight failure), \texttt{scan.py} (the table), \texttt{sym.py} (Lemma~\ref{lem:trace}),
\texttt{lemma\_check.py} and \texttt{ostrowski\_check.py} (Lemmas~\ref{lem:word} and~\ref{lem:zeck}),
\texttt{lam1.py} and \texttt{lam1\_norm.py} (Lemma~\ref{lem:escape} and the finite check in
Theorem~\ref{thm:one}). An independent program, \texttt{recheck.py}, shares no code with these: it works with the
Laplacian matrices directly, recounting the deficits numerically for $n\le700$, matching the double eigenvalues
at $n=4F_k$ with the spectrum of the twisted cycle, and recomputing the finite part of Theorem~\ref{thm:one} as the
exact rank of $L_n-I$ over $\Q$. \texttt{mutants.py} plants eleven wrong variants across the programs; each is
rejected. The README gives commands and running times. The archive at the DOI above is identical to the folder at
tag \texttt{fibonacci-cycle-eigenvalues-v2}.

\section*{Acknowledgements}
The question is Scott M.~Foltz's. The proofs, the programs, the Lean formalisation and this text were produced with Claude
Opus~5.5 (Anthropic) under the author's direction; OpenAI Codex reviewed the argument and the programs. The author is
responsible for the content of this preprint.

\end{document}